\documentclass[11pt,a4paper,twoside]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern,microtype}
\else
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\ifXeTeX
  \DeclareMathSizes{10.95}{10.95}{8}{7}
  \DeclareMathSizes{10}{10}{7}{5}
  \DeclareMathSizes{9}{9}{7}{5}
\fi
\usepackage{booktabs,array,enumitem,graphicx}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{18324C}
\definecolor{tealblue}{HTML}{006355}
\definecolor{copper}{HTML}{99431C}
\newcommand{\PaperTitle}{Lower Bounds for Distributed Point Functions and Locally Decodable Codes with Joint Privacy}
\newcommand{\ShortTitle}{Joint Privacy in DPFs and Local Decoding}
\usepackage[breaklinks=true,bookmarksnumbered=true,bookmarksdepth=2,
 colorlinks=true,linkcolor=ink,urlcolor=tealblue,citecolor=tealblue,
 pdfauthor={Junru Li},pdftitle={\PaperTitle}]{hyperref}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\E}{\mathbb E}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgnset}{\{-1,1\}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}

\newcommand{\mass}{\mathsf p}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Id}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\title{\Large\bfseries Lower Bounds for Distributed Point Functions\\
and Locally Decodable Codes with Joint Privacy}
\author{Junru Li\thanks{This work was primarily generated by GPT-6.3 Astra.
The author understands the research questions and the results but does not
understand the intermediate steps of the proofs.}}
\date{December 22, 2026}
\begin{document}
\maketitle
\begin{abstract}
How much space is needed to hide an address from any $t$ of $n$
servers? For fixed $n>2t$, put $\alpha=1+2/(n-2t)$. We prove that
the longest key of a perfectly $t$-private, exact additive distributed
point function on $N$ addresses has at least
$\alpha(\log N-\log\log N)-O_{n,t}(1)$ bits over every finite abelian
group. A binary code for $k$ bits needs
$\Omega((k/\log k)^\alpha)$ positions if a nonadaptive decoder reads
$n$ bits, any $t$ probe locations jointly hide the requested index,
and decoding has constant positive advantage on every clean word.
The encoder may be nonlinear. Both bounds follow from a product
inequality that allows unequal key or query alphabets.
For $n=2t+1$ we obtain $\Omega(k^3/\log^2 k)$ positions and at least
$3\log(N/t)-2\log\log(N/t)-20$ bits per key on average for $N\ge2t$.
The latter estimate allows growing $t$. The cubic bound also holds
for ordinary three-query locally decodable codes with adaptive decoders.
\end{abstract}

\section{Introduction}
A user who downloads an entire database can read any bit without
revealing which one. The goal of \emph{private information retrieval}
(PIR)~\cite{CGKS} is to achieve the same privacy with much less
communication. In one approach, the user sends each server a key for a
\emph{distributed point function} (DPF)~\cite{GI}. In another, the servers
store a database encoded with a \emph{locally decodable code}
(LDC)~\cite{KT,Ysurvey}, and the user asks each server for one bit of
the codeword. How short can the keys and
codewords be if the requested index must remain hidden from any $t$
of the $n$ servers acting together?

To see what a DPF key does, consider a private write. A user wants to
increment one of $N$ counters in a histogram of search terms. Each
server expands its key into a vector and adds it to its share of the
histogram. The vectors sum to the desired update, yet any $t$ keys
together reveal nothing about the chosen term. What the final
histogram reveals is a separate question.

DPFs also help reduce communication in secure computation.
Boyle et al.~\cite{BCGIKS} use DPF keys to share a sparse vector in a
\emph{pseudorandom correlation generator} (PCG) for silent oblivious
transfer. Under computational assumptions, their PCG lets two parties
expand short correlated seeds into many pseudorandom instances of
oblivious transfer without further communication.

An LDC lets a reader recover one bit by probing a few random positions
in an encoded file, even after a fixed fraction of the file has been
corrupted. For a set stored as an encoded indicator vector, this gives
a way to test membership despite errors~\cite{CGW}.

To use an LDC for PIR~\cite{BIK,GKST,KT,Ysurvey}, let each of $n$ servers
store the same $m$-bit codeword. The user runs a nonadaptive $n$-query
decoder, sends one probe location to each server and decodes the
requested bit from $n$ one-bit replies. Each query costs
$\lceil\log_2 m\rceil$ bits. If each probe is uniform, no single server
learns the index. Joint privacy of any $t$ probes hides it even when
$t$ servers compare their queries.

\paragraph{Private reads from DPF keys.}
Suppose each server stores a copy of a binary database $x$.
Over $\F_2$, let the vectors $V_j$ expanded from the keys add to
the unit vector $e_i$. Server $j$ can return one bit, since
\[
  \underbrace{\sum_{j=1}^{n}\langle V_j,x\rangle}_{\text{sum of the replies}}
    =\left\langle\sum_{j=1}^{n}V_j,x\right\rangle=x_i .
\]
This gives one-round PIR~\cite{GI}
with one key sent to each server. Now tabulate all possible replies,
one entry $\langle v,x\rangle$ for each pair $(j,v)$ of a server and a
possible evaluation vector. The same keys select $n$ entries that
recover $x_i$. A coalition that learns nothing from its keys also
learns nothing from the corresponding probe locations. The number
of possible vectors determines the length of the table. Duplicating
frequently read entries makes this decoder tolerate errors as well
(Section~\ref{sec:binary}).

\paragraph{Why joint privacy matters.}
The Hadamard code stores $H(x)_u=\langle u,x\rangle$ for every
$u\in\F_2^k$. Query a uniform $U$ and $U+e_i$. The XOR of the
answers is $x_i$, and the probability of hitting an error is at most
$2\delta$ if a fraction $\delta$ of the word is corrupted. Either
location alone is uniform. Together they reveal $i$ exactly.
Thus protecting several locations at once places a real restriction
on the decoder.

For $n=2t+1$, recent constructions give $N^{o(1)}$ key bits and
codes of length $m$ with $\log m=k^{o(1)}$ for $k$ message bits~\cite{Li,Z}.
At $n\le2t$, two private groups cover all servers and force linear
key length~\cite{Z}. What does privacy cost for $n>2t$? With six
servers and privacy for pairs, our longest-key lower bound is
$2\log N-2\log\log N-O(1)$ bits. A six-probe code with the same
privacy needs $\Omega(k^2/\log^2 k)$ positions. Both exponents
come from the $n-2t$ positions left outside two private groups.

\subsection{Two Models of Joint Privacy}
We use binary logarithms, $[N]=\{1,\ldots,N\}$ and fixed
$1\le t<n$ unless stated otherwise.

\paragraph{Distributed point functions.}
For an address $i\in[N]$, a dealer samples $n$ keys
$K_1,\ldots,K_n$. Server $j$ can evaluate its key at any address
without communicating. Write $V_j\in G^N$ for its full vector of
evaluations, a deterministic function of $K_j$, where $G$ is a finite
abelian group. For a fixed nonzero payload $g\in G$, exact additive
reconstruction means that, with probability one,
\begin{equation}\label{eq:dpf}
        \sum_{j=1}^n V_j=u_i,\qquad (u_i)_v=g\,\Id_{\{v=i\}} .
\end{equation}
Perfect $t$-privacy means that for each $A\subseteq[n]$ of size at
most $t$, the law of the entire tuple $K_A=(K_j)_{j\in A}$ is
independent of $i$. Our lower bounds apply also to a scheme hiding a
variable payload, since we can fix one nonzero value. Computation is
unrestricted.

\paragraph{Locally decodable codes.}
We identify bits with signs by $b\mapsto(-1)^b$.
An ordinary binary $(n,\delta,\eps)$-LDC encodes
$x\in\sgnset^k$ as $C(x)\in\sgnset^m$. On every word within Hamming
distance $\delta m$ of $C(x)$, the decoder recovers any requested
$x_i$ with probability at least $1/2+\eps$ using at most $n$ probes.
It may choose later probes using earlier answers. We take
$\delta,\eps>0$ constant.

For the joint privacy bound we need success only on clean words.
A nonadaptive decoder chooses $Q_1,\ldots,Q_n$ before seeing the
answers and recovers $x_i$ with probability at least $1/2+\eps$ for
every $x,i$ on $C(x)$. Its answer rule may be randomized.
For every $A\subseteq[n]$ with $|A|\le t$, perfect privacy requires
the law of $Q_A$ to be independent of $i$. We also allow the following
relaxation. For each $A$ there is a probability law $\mu_A$ such that
for a fixed $\lambda\ge1$,
\begin{equation}\label{eq:smooth}
  \Pr[Q_A=z\mid\text{request }i]\le\lambda\mu_A(z)
                       \qquad\text{for every }i,z .
\end{equation}
At $\lambda=1$ the two laws coincide. They may concentrate on a
few locations, so privacy alone need not give error tolerance.

\subsection{Main Theorem}
Put $w=\log N$. If $K_j$ has $s_j$ bits, it can produce at most
$2^{s_j}$ distinct vectors. Write $m_j=|\supp V_j|$ and $m_*=\max_j m_j$.

\begin{theorem}[DPF and LDC lower bounds for $n>2t$]\label{thm:main}
For fixed integers $n>2t\ge2$ put
\[
     r=n-2t,\qquad \alpha=1+\frac2r,\qquad
     F_{n,t}=\min_{1\le d\le r}(2t+d)\left(1+\frac2d\right).
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item {\normalfont\bfseries Distributed point functions.}
Every perfectly $t$-private additive DPF satisfying~\eqref{eq:dpf}
has $m_*=\Omega_{n,t}((N/\log N)^\alpha)$. In particular, its
fixed key lengths satisfy
\begin{align}
    \max_j s_j&\ge \alpha(w-\log w)-O_{n,t}(1),\label{eq:equal}\\
    \sum_{j=1}^n s_j&\ge F_{n,t}(w-\log w)-O_{n,t}(1).\label{eq:total}
\end{align}
The constants are uniform in the group and the nonzero payload.
\item {\normalfont\bfseries Locally decodable codes.}
For any binary encoder with a nonadaptive decoder
satisfying~\eqref{eq:smooth} and advantage $\eps$, the code length obeys
\begin{equation}\label{eq:ldc}
           m=\Omega_{n,t,\lambda,\eps}
                \left((k/\log k)^\alpha\right).
\end{equation}
The encoder may be nonlinear. For $t=1$, the same bound holds for
ordinary $n$-query LDCs with fixed error tolerance and advantage,
including adaptive decoders.
\end{enumerate}
\end{theorem}

Table~\ref{tab:examples} shows why the total cost needs its own coefficient.

\begin{table}[!htb]
\centering
\caption{Key coefficients of $\log N$ and powers of $k$ in Theorem~\ref{thm:main}.}\label{tab:examples}
\small\begin{tabular}{@{}ccccc@{}}
\toprule
$(n,t)$ & $r$ & Longest key & Total length & LDC exponent\\
\midrule
$(3,1)$&1&3&9&3\\
$(5,2)$&1&3&15&3\\
$(6,2)$&2&2&12&2\\
$(7,2)$&3&$5/3$&$35/3$&$5/3$\\
$(8,2)$&4&$3/2$&$35/3$&$3/2$\\
$(10,3)$&4&$3/2$&15&$3/2$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A Sharper Bound When One Position Remains}
\begin{theorem}[The case $n=2t+1$]\label{thm:one}
For a DPF as in Theorem~\ref{thm:main}\textup{(i)}, whenever $N\ge2t$,
\begin{equation}\label{eq:newmain}
    \max_j s_j\ \ge\ \frac{1}{2t+1}\sum_{j=1}^{2t+1}s_j
           \ \ge\ 3\log(N/t)-2\log\log(N/t)-20 .
\end{equation}
This inequality holds also for growing $t$. Under the hypotheses
of Theorem~\ref{thm:main}\textup{(ii)}, the code length satisfies
\begin{equation}\label{eq:ldcsharp}
                  m=\Omega_{t,\lambda,\eps}(k^3/\log^2 k).
\end{equation}
For an ordinary three-query LDC the constant depends only on the
error tolerance and advantage. With exact nonadaptive XOR recovery
and perfect joint privacy, $k\ge2t$ implies the explicit bound
$m\ge (k/t)^3/(2^{20}\log^2(k/t))$.
\end{theorem}

For three servers, summing~\eqref{eq:newmain} gives at least
$9w-6\log w-O(1)$ bits in total. For five probes, privacy for pairs requires
$\Omega(k^3/\log^2 k)$ positions. For an ordinary five-query LDC
our argument gives $\Omega((k/\log k)^{5/3})$.

\subsection{Unequal Alphabets and Adaptive Decoders}
The following inequality is the main tool for the DPF part of
Theorem~\ref{thm:main}. Its counterpart for code positions appears
in Corollary~\ref{cor:block}.

\begin{theorem}[Product bound and variable costs]\label{thm:prod}
Let $r=n-2t\ge1$ and $D=1+\sum_j\log m_j$. There is a constant
$c_n>0$ such that, for every $S\subseteq[n]$ of size $r$ and every
integer $2\le L\le c_n N/D$,
\begin{equation}\label{eq:prod}
          \prod_{j\in S}\max\{1,m_j/L\}>L^2 .
\end{equation}
The total expected key length and the sum of individual evaluation
entropies are each at least $F_{n,t}w-O_{n,t}(\log w)$.
\end{theorem}

The inequality holds in particular for the $r$ smallest alphabets.
A one-element alphabet contributes a factor of one. If a scheme uses
only $h$ active servers, adding $n-h$ empty keys preserves its privacy
and total cost. The minimum in~\eqref{eq:total} accounts for this
possibility. The optimal coefficient remains open.

For $n=6$ and $t=2$, if two keys have at most $\log N$ bits each,
the other four must have total expected length $\Omega(\sqrt N)$.
Section~\ref{sec:unequal} gives the full tradeoff and a corresponding
bound for codes with unequal blocks. When the $r$ remaining servers
also form a private group, we can count their distinct sums.

\begin{theorem}[Three private groups]\label{thm:three}
If $1\le r\le t$ and $\sum_j s_j\le Cw$, then for every $r$-set $S$
\begin{equation}\label{eq:sharp}
 \log\left|\supp\left(\sum_{j\in S}V_j\right)\right|
    \ge 3w-2\log w-O_C(1).
\end{equation}
\end{theorem}

At $n=2t+1$ this is a bound on each key under the stated total
budget. Without that budget,~\eqref{eq:newmain} controls the average.

For an adaptive decoder, probe locations can depend on earlier
answers. We therefore specify the received word used to test privacy.

\begin{corollary}[Adaptive probes with joint privacy]\label{cor:adaptive}
For an ordinary adaptive LDC, pad the transcript to $n$ locations by
a fixed dummy symbol. Suppose~\eqref{eq:smooth} holds when running
on a uniformly random received word, or holds separately on every
word within distance $\delta m$ of one fixed encoding, allowing the
reference law to depend on the received word. Then~\eqref{eq:ldc}
holds for $n>2t$, with~\eqref{eq:ldcsharp} for $n=2t+1$. The
constants may also depend on $\delta$.
\end{corollary}

\subsection{Prior Work on Constructions}\label{sec:upper}

\paragraph{Applications of private writes.}
Gilboa and Ishai introduced DPFs~\cite{GI}. Boyle, Gilboa and
Ishai~\cite{BGI,BGI2} developed function secret sharing, in which the
dealer can share other families of functions as well.
Riposte~\cite{Riposte} uses private writes to hide which slot in a
message board a sender chose. In private heavy hitters, the goal is
to find frequent strings. Boneh et al.~\cite{HH} use incremental DPFs
so that the servers can count reports matching successive prefixes
without receiving a separate key for each prefix. Boyle et al.~\cite{Survey} survey these and other applications.

\paragraph{From local decoding to sharing a point.}
To obtain an additive binary DPF from an LDC, exact XOR recovery
is especially useful. Run the decoder on every unit message using
the same probe locations. Stacking the answers gives vectors whose
sum is the desired point function~\cite{BGIK}. Section~\ref{sec:binary}
gives both directions with joint privacy and unequal probabilities.

Yekhanin~\cite{Y} gave three-query codes of subexponential length
for infinitely many message lengths assuming infinitely many Mersenne
primes. Efremenko~\cite{Efr} removed the assumption using matching
vectors. The vectors encode indices so that their inner product
distinguishes equality from inequality. This approach also led to
two-server PIR~\cite{DG}. A \emph{share conversion} lets each server
locally turn a share of such an inner product into a share of an
equality test~\cite{BIKO}.

Boyle, Gilboa, Ishai and Kolobov~\cite{BGIK} obtained four-server
DPFs with perfect privacy for cyclic groups of odd prime-power order.
Their three-server construction for prime outputs has statistical
privacy, which permits a small difference between key distributions.
Li, Ke and Zhang~\cite{LKZ} covered powers of two. Together these results give
four-server keys of $2^{O_G(\sqrt{\log N\log\log N})}$ bits for
any fixed finite abelian group $G$. Deng and
Zhang~\cite{DZ} shortened keys for prime outputs using the derivative
method of Ghasemi, Kopparty and Sudan~\cite{GKS}. These short-key
results protect one server at a time.

\paragraph{What changes with collusion.}
Li, Ke and Zhang~\cite{LKZ} also obtained threshold privacy from the
geometric PIR of Woodruff and Yekhanin~\cite{WY} and asked whether the keys can have
$N^{o(1)}$ bits with collusion. There is a specific obstacle
to extending the share conversion route. For $t\ge2$ and $\gcd(a,q)=1$,
Alon~\cite[Theorem~3.1]{Alon} rules out the conversion from linear
shares over $\Z_a$ to additive shares over $\F_q$ in the framework
of~\cite{ABL}. This leaves other kinds of correlated keys available.
For example, Alman, Huang and Yeo~\cite{AHY} use nonlinear sharing
to obtain $t$-private PIR on $t+1$ servers. A general PIR protocol
may give the client a long answer and let it use private information
in reconstruction. In~\eqref{eq:dpf}, each server contributes one group
element and addition alone must recover the point function.

\paragraph{Recent upper bounds.}
Table~\ref{tab:upper} compares key lengths with the logarithm of
the code length. Write $J(u)=\log\log u$ for $u\ge4$. Ragavan~\cite{R} and Ball,
Podolskii and Prior~\cite{BPP} obtained two-server PIR with
$2^{O(J(N)^2)}$ communication. Their three-query results illustrate
why the answer rule matters. Ball et al.\ obtain a binary code with
$\log m\le 2^{O(J(k)^2)}$ and clean-word success at least $3/4-o(1)$.
Their exact binary XOR construction and Ragavan's three-query
construction give $\log m\le 2^{O(J(k)^3)}$.
Bhattacharyya~\cite{Bha} combines the row polynomials of~\cite{R}
with the binary decomposition of~\cite{BPP} to obtain the quadratic
exponent with exact XOR recovery.

\begin{table}[!htb]
\centering
\caption{Selected upper bounds. A row with exponent $h$ gives at most
$2^{O(J(N)^h)}$ bits per DPF key or $\log m\le 2^{O(J(k)^h)}$ for a
binary code. Constants may depend on fixed $t,G$. All DPFs in the
table are exact and perfectly private. XOR means exact recovery on
the clean word.}\label{tab:upper}
\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcclc@{}}
\toprule
Construction & $n$ & $t$ & Object & $h$\\
\midrule
Ragavan~\cite[Cor.~10.4--10.5]{R} & $4$ & $1$ & Binary DPF and XOR code & $2$\\
Ragavan~\cite[Cor.~10.7--10.8]{R} & $3$ & $1$ & Binary DPF and XOR code & $3$\\
Ball et al.~\cite[Thm.~25(c)]{BPP} & $3$ & $1$ & Code with clean-word error & $2$\\
Ball et al.~\cite[Thm.~27]{BPP} & $3$ & $1$ & DPF over a selected $\F_p$ & $2$\\
Ball et al.~\cite[Thms.~29--30]{BPP} & $3$ & $1$ & Binary DPF and XOR code & $3$\\
Bhattacharyya~\cite[Thm.~1]{Bha} & $3$ & $1$ & XOR code & $2$\\
Zyskind~\cite[Thm.~1.2, Cor.~6.2]{Z} & $2t+1$ & $t$ & Binary DPF and XOR code & $2$\\
Li~\cite[Thm.~1.2]{Li} & $2t+1$ & $t$ & DPF over any fixed $G$ & $2$\\
\bottomrule
\end{tabular*}
\end{table}

Zyskind~\cite{Z} gives exact binary XOR decoding with every $t$
of $2t+1$ probes jointly private. Each probe is uniform, so a
$\delta$ fraction of errors costs at most $(2t+1)\delta$ in success
probability. Li~\cite{Li} obtains the same key-length bound for
each fixed finite abelian group, with $N^{o(1)}$ time to evaluate
one point. Appending empty keys or unused probes gives the same upper
bounds for $n>2t+1$.

\paragraph{Reading the gap.}
For three servers, our key lower bound is logarithmic in $N$ and
the upper bound is $2^{O((\log\log N)^2)}$ bits. For three queries,
the lower bound is nearly cubic in $k$, whereas the upper bound in
Table~\ref{tab:upper} controls $\log m$. It is consistent with our
lower bounds that the key length is $O(\log N)$ and the code length
is polynomial in $k$.

Allowing more servers changes the upper bounds. For $t=1$,
Ragavan~\cite[Corollaries~10.9(c) and~10.10]{R} obtains
$O(\log^2 N\log\log N)$ bits per key with $O(\log\log N)$ servers.
The corresponding binary code uses $O(\log\log k)$ probes and has
$\log m=O(\log^2 k\log\log k)$. Theorem~\ref{thm:main} fixes $n,t$.
The growing-$t$ estimate in Theorem~\ref{thm:one} requires $n=2t+1$.

\subsection{Earlier Lower Bounds and the Scope of Our Results}
\paragraph{Ordinary binary codes.}
Katz and Trevisan~\cite{KT} related error tolerance to decoders that
spread their queries across the word. Goldreich et al.~\cite{GKST}
proved lower bounds for linear codes and PIR. Kerenidis and de
Wolf~\cite{KdW} proved exponential length for two queries. For even
$q\ge4$, their method yields the exponent $q/(q-2)$ up to powers of
$\log k$. For odd $q$, adding one unused probe gives only
the exponent $(q+1)/(q-1)$.

Alrabiah et al.~\cite{AGKM} proved
$m=\Omega(k^3/\log^6 k)$ for three queries using spectral methods
for constraint satisfaction problems~\cite{GKM}. Hsieh et al.~\cite{HKMCS}
obtained a sharper logarithmic factor for linear codes. Basu et
al.~\cite{BHKL} and Janzer and Manohar~\cite{JM} obtained the
exponent $q/(q-2)$ for all odd $q\ge3$. For fixed error tolerance
and advantage, the comparison at $q=3$ is
\begin{center}
\begin{tabular}{@{}ccc@{}}
Alrabiah et al.~\cite{AGKM}&Janzer and Manohar~\cite{JM}&Theorem~\ref{thm:one}\\[2pt]
$\Omega(k^3/\log^6 k)$&$\Omega(k^3/\log^3 k)$&$\Omega(k^3/\log^2 k)$
\end{tabular}
\end{center}
The last bound saves a factor $\log k$ over~\cite[Theorem~1]{JM}
and allows nonlinear encoding and adaptive queries.
For ordinary codes with $q\ge4$ our result gives the familiar
polynomial exponent.

\paragraph{How much do the other private groups add?}
For exact private XOR decoding one can fix $t-1$ probes. Each
remaining probe still hides the request, because together with the
fixed probes it belongs to a private group. The XOR of the fixed
answers is a function of the message and can be folded into one
remaining block. This leaves $q=n-t+1$ probes. Section~\ref{sec:comparison} makes the reduction precise,
including the passage to ordinary codes. Comparing the powers of
$k$ gives
\[
   \underbrace{1+\frac{2}{n-t-1}}_{\text{after fixing $t-1$ probes}}
   \quad<\quad
   \underbrace{1+\frac{2}{n-2t}}_{\text{using both groups}}
   \qquad (t>1).
\]
For $(n,t)=(6,2)$ the exponents are $5/3$ and $2$. Our proof also
allows a general answer rule with error. In that setting conditioning
on probes could destroy the advantage for some messages.

\paragraph{When two private groups suffice.}
For binary DPFs with hidden payload, Zyskind~\cite[Theorem~6.1]{Z}
shows that each side of a partition into two private sets must hold
at least $N$ bits. For threshold privacy such a partition exists
exactly when $n\le2t$. Section~\ref{sec:twoblocks} gives conditional
entropy bounds for general groups and fixed or hidden payloads, and
determines the minimum total fixed length up to an additive constant.
Lu, Wang and Ren~\cite{LWR} study two-party sharing of sparse functions
with statistical privacy and possible errors on batches of inputs.
A point function is the case of sparsity one. Their batch error model
and our exact reconstruction requirement lead to different questions.

\paragraph{Why the model matters.}
Changing the way servers combine their outputs can change the key
length substantially. In a two-party scheme of
Zyskind~\cite[Theorem~1.1]{Zeq}, the decoder tests whether the two
output symbols agree. With $O(\log\log N)$ bits per output, the keys
have $O(\log N)$ bits. This equality test does not supply the additive
identity needed for the private read in the introduction.
With computational privacy, short keys are possible even against
$n-1$ colluding servers under assumptions such as one-way
functions~\cite{Liu,Zowf}. Our privacy condition requires equality
of distributions.

PIR also separates the length of a request from the size of its
reply. Liu~\cite{Liu} gives perfect privacy against $n-1$ servers
with $O(\log N)$ request bits per server and $O(N^\eta)$ reply
bits for every fixed $\eta>0$ and fixed $n$.
For fixed $n\ge3$, Zyskind~\cite{Z} and Li~\cite{Li} give total
communication $2^{O_n(J(N)^2)}$ against $n-1$ colluding servers.
Li also achieves $N^{o(1)}$ time on a database with a single one
at a given position. Other work reduces online computation after
preprocessing~\cite{Jo,R,Z2}.

The unit of communication also matters. For two-server arithmetic
PIR over finite fields, Wang~\cite[Theorems~1--2]{W} gives
$2^{O(J(N)^2)}$ field elements with error at most $2^{-N}$, and
$2^{O(J(N)^2\log J(N))}$ with zero error.
Ragavan~\cite[Theorem~11.9]{R} proves a communication lower bound
for two-server PIR with linear reconstruction, and Wang~\cite{Wtable}
bounds the table cost of a particular Boolean design for PIR.
These results concern different resources. We count DPF key bits
and binary code positions, allowing arbitrary computation.

\paragraph{Organization.}
Section~\ref{sec:overview} explains the argument. Sections~\ref{sec:model}
and~\ref{sec:matrix} develop the common representation and the matrix
estimate. Sections~\ref{sec:product} and~\ref{sec:walk} prove the
product inequality and the three-block refinement. Section~\ref{sec:conseq}
derives the main results, and Sections~\ref{sec:uniform}
and~\ref{sec:twoblocks} treat growing thresholds and the case $n\le2t$.

\section{Technical Overview}\label{sec:overview}
Consider an exact XOR decoder with six probes and privacy for pairs. Group the first two
probes into a symbol $B$, the next two into $C$, and leave the last
two alone. We now have four symbols. Each has a distribution
independent of the requested bit, so it is tempting to apply a
four-query bound. The problem is that $B$ and $C$ can each have
$m^2$ possible values. Even a quadratic lower bound on the largest
of the four alphabets would then give only a linear bound on $m$,
up to logarithms. Our proof uses the two large alphabets only
through the logarithms of their sizes.

\paragraph{One representation for both problems.}
For a binary DPF, take a random database and write its bits as signs
$x_i$. The private read in the introduction expresses $x_i$ as a
product of $n$ signs, one computed from each key and the database.
A character of $G$ turns addition into multiplication and gives a
correlated product for general groups. For a binary decoder, expanding
the answer rule in the Fourier basis writes it as a weighted sum of
products. Section~\ref{sec:model} keeps track of the weights so that
the law of each private group still bounds its contribution. This
step allows nonlinear codes, nonuniform keys and arbitrary answer
rules.

\paragraph{From products to a matrix.}
Spectral proofs for LDCs use a large matrix to encode many products
at once~\cite{AGKM,BHKL,JM}. In the usual set representation, a
matrix entry represents a product on the symmetric difference of
its row and column sets. Signs at their common positions cancel.
We use ordered lists of random symbols. For example, if two lists
differ in a single slot, the product of the signs in the first
list times the product in the second keeps just the two signs in
that slot. For complex numbers of modulus one we conjugate one
side. Sampling with replacement lets the lists follow the actual
distribution of a private group, including atoms of very different
sizes.

Split the symbols between two sides. On each side, insert each
specified symbol into a random slot of its own list of length $L$,
using common random entries as fillers. The matrix argument needs
a bound on how much the insertion changes the probabilities of
list states. Section~\ref{sec:matrix} bounds the second moment of
this change by considering which slots coincide in two independent
insertions. If the moments are bounded on both sides, a trace
estimate for a random signed sum of matrices gives
$k=O(L(1+\log M))$, where $M$ is the product of all alphabet sizes.
Here $k=N$ for the DPF application. The dimension enters only through
a logarithm.

\paragraph{Which symbols fit on a side?}
Write $r=n-2t$. A block of $t$ jointly private symbols has a
reference distribution that bounds its marginal. For each of the
other $r$ symbols write $m_j$ for its alphabet size and put
$R_j=\max\{1,m_j/L\}$. In the second moment, a specified slot
coincides with probability $1/L$. One marginal bound pays for the
first coincident symbol. Each additional symbol can contribute a
factor of order $m_j/L$. Thus one block and a set $X$ of remaining
symbols fit on one side whenever $\prod_{j\in X}R_j\le L$.

In the six-probe example one extra symbol goes on each side. If
$m\le L^2$, both sides fit. Taking $L$ to be a sufficiently small
multiple of $k/\log k$ contradicts $k=O(L(1+\log M))$ for polynomial
$m$. This gives the quadratic exponent. In general, we want the
same contradiction whenever
\[
                   \prod_{j=1}^{r} R_j\le L^2.
\]
The product must therefore exceed $L^2$. If all $m_j\le b$, this
forces $b>L^{1+2/r}$. This calculation explains the exponent in
Theorem~\ref{thm:main}.

\paragraph{A symbol that cannot be assigned to either side.}
The product condition does not guarantee a partition. Three factors
of size $L^{2/3}$ are already a counterexample. Multiply the factors
in order and set aside the first symbol $a$ for which the running
product exceeds $L$. The product before $a$ and the product after
$a$ are each at most $L$. We pair tuples with the same value of
$a$, so its two factors cancel. A new endpoint takes the $B$ side
of one tuple and the $C$ side of the other.

Pairing can concentrate the distribution on a few partial tuples.
The treatment of frequent sets in odd-query bounds~\cite{AGKM,JM}
suggests removing them first. Section~\ref{sec:product} uses two
different tests. If a frequent tuple contains $C$, its reference
mass can be compared with that of $C$ itself. If it omits $C$, we
compare with the marginal of $a$ and bound both the number of
possible tuples and their mass for any one request. We repeat the
tests on the other side. The remaining estimates cover every way
in which two insertions can overlap.

\paragraph{Where the logarithm is saved.}
When $r=1$, only $a,B,C$ remain. Make a graph between $B$ and
pairs $(a,C)$, coloring each edge by the requested index and
weighting it by its probability. If many pairs carry too much
weight, a short random walk on a subgraph is unlikely to repeat
a color. On paths with distinct colors, the product of the
corresponding message signs selects a Fourier coefficient. The
sum of their squares is bounded, contradicting the required
decoding advantage. Section~\ref{sec:walk} uses this argument to
bound the remaining weight at each pair. The list estimate then
allows $L$ of order $1+\sqrt{m_a/k}$, yielding
$m_a=\Omega(k^3/\log^2 k)$. For $r>1$ there are additional overlaps
involving only some of the remaining symbols, which this walk does
not control.

\section{A Common Model for the Two Problems}\label{sec:model}
For each $i\in[k]$ take a nonnegative measure $P_i$ on labeled tuples
$e$ of symbols, one symbol per position. Parallel tuples with different
labels are allowed. Each measure has mass at most one. Every position
has a probability law that dominates its marginal pointwise for all
$i$. We use the term \emph{reference law} for such a bound. Each
symbol $v$ has a function $z_v\colon\sgnset^k\to\mathbb C$ of modulus
one. We distinguish symbols in different positions. Each tuple
has a phase $\sigma_e$ of modulus one. For independent uniform signs
$x=(x_1,\ldots,x_k)$, suppose
\begin{equation}\label{eq:score}
 \Rea\,\E_x\sum_{i=1}^k x_i\sum_e P_i(e)\sigma_e
             \prod_{v\in e}z_v(x)\ \ge\ \gamma k,\qquad 0<\gamma\le1 .
\end{equation}
All measures can be taken finite. Sums over prescribed symbol
values include all compatible labels. Passing to a submeasure
preserves marginal domination. When we restrict an alphabet we can
condition its reference law on that alphabet, thereby increasing the
reference masses there. Empty selections have zero score.

\subsection{From a DPF to Functions of Signs}
Take $k=N$. There is a character $\chi\colon G\to\mathbb C$ with
$|\chi(g)-1|\ge\sqrt3$. Indeed the restrictions of the characters
to $\langle g\rangle$ give all characters of that cyclic group.
To see this, the characters of $G$ separate points by the cyclic
decomposition of $G$. A proper subgroup of the characters of
$\langle g\rangle$ would have a common nonzero element in its kernel.
Choose the root of unity nearest to $-1$.

For each evaluation vector $v$, let
\[
            z_v(x)=\chi\left(\sum_{\ell:\, x_\ell=-1}v_\ell\right).
\]
In a tuple for address $i$, the product is $1$ when $x_i=1$ and
$\chi(g)$ when $x_i=-1$. One common phase makes the correlation
$|1-\chi(g)|/2$. Each tuple thus contributes at least $\sqrt3/2$
times its mass. For a block of at most $t$ servers use its sum vector
as the symbol. The product rule for characters gives its function,
and privacy gives its reference law. This also works after retaining
an address-dependent event with its original probabilities.

\subsection{From a Private Decoder to Products}
For~\eqref{eq:smooth}, fix the request and the decoder coins. Expand
the answer as a function of its $n$ read bits in the Fourier basis on
$\sgnset^n$. Every coefficient has absolute value at most one.
The absolute values of all $2^n$ coefficients sum to at most $2^n$.
A term indexed by $U\subseteq[n]$ uses symbols $(Q_j,\Id_{\{j\in U\}})$.
A one flag gives the codeword sign at that location and a zero flag
gives the constant one. Use the sign of the coefficient as the phase,
and its absolute value divided by $\lambda 2^n$ as the mass, averaged
over the coins. On a block $A$ with fixed flags there are
$2^{n-|A|}$ compatible terms. Its marginal at any tuple of locations
and flags is at most $2^{-|A|}\mu_A$ at those locations. Hence we
can group any such block into a single symbol. Clean success implies
\eqref{eq:score} with $\gamma=2\eps/(\lambda 2^n)$ by averaging
over the uniform message. Repeated queries cause no difficulty.

\subsection{Ordinary Adaptive Decoders}
We give the disjoint-set reduction for completeness. It is a version
of the smooth decoding and parity reductions
in~\cite{AGKM,GKST,KT,KdW}. For each bit $i$ start with an empty
set of used locations. While at
most $\delta m$ are used, replace those locations by $+1$ and leave
the rest of the encoding intact. Some fixed decision tree of depth
at most $n$ has correlation at least $2\eps$ with $x_i$, averaged
over the uniform message. Each leaf indicator is a product of
factors $(1\pm y_v)/2$. Its expansion has coefficient absolute sum
at most one, including after replacing used locations and reducing
$y_v^2=1$. There are at most $2^n$ leaves. Since a constant has zero
correlation, a signed product on a nonempty set of at most $n$ unused
locations has correlation at least $2\eps/2^n$. Mark this set used.

For each $i$ this gives at least $\delta m/n$ disjoint sets. Append
$(n-1)m$ constant locations and pad the sets to ordered $n$-tuples,
keeping them disjoint within each $i$. Give each tuple mass $1/(nm)$.
Uniform laws on the $nm$ locations dominate each single marginal.
This proves~\eqref{eq:score} with $\gamma\ge 2\eps\delta/(2^n n^2)$.
The argument gives no such domination for tuples of two locations.

\subsection{Adaptive Transcripts with Joint Domination}
To prove Corollary~\ref{cor:adaptive}, fix the coins and ignore
inconsistent leaves of the decision tree. A feasible leaf reading
$s$ distinct locations has indicator
$\prod_{v}(1+\xi_v y_v)/2$, with one prescribed sign $\xi_v$
per distinct location. On a uniform word it is reached with
probability $2^{-s}$. Expand the indicator times the output sign.
Each term has absolute coefficient $2^{-s}$. Flag only the first
occurrence of each location in that term. The ordered query tuple
and the flags determine the product of code symbols.

More generally, suppose a distribution on test words reaches
each such leaf with probability at least $c\,2^{-s}$ for every
fixed tree, and the resulting location law satisfies~\eqref{eq:smooth}
with parameter $\lambda$. For each fixed transcript and fixed flags
on $A$, at most $2^{n-|A|}$ terms are compatible. Use absolute
coefficients multiplied by $c/(\lambda 2^n)$ as weights and average
over coins. Summing over leaves and coins gives marginal domination
by $\mu_A$ times the uniform flag law, exactly as above. The score
on clean messages is at least $2c\eps k/(\lambda 2^n)$.

For a uniform word take $c=1$. For the second hypothesis start at
the specified encoding, choose $\floor{\delta m}$ random positions
without replacement and fill them with fresh independent signs.
The distribution is supported in the allowed ball. For large $m$,
the chance of including all $s\le n$ prescribed locations is at least
$(\delta/2)^n$ by multiplying the successive inclusion probabilities.
Conditional on including them the required signs have probability
$2^{-s}$. Take $c=(\delta/2)^n$ and average the reference laws over
the test word. Small $m$ is harmless since positive clean advantage
forces injectivity and hence $m\ge k$. The code estimates in
Section~\ref{sec:conseq} now apply.

\section{Lists and Matrices}\label{sec:matrix}
\subsection{How Much Does Planting Change a List?}
Let $\mathcal J$ be a finite set of roles. For each $j$ draw a list
of $L$ independent symbols with law $\rho_j$, independently across
roles. Let $P$ be a measure of mass at most one on symbol tuples.
Assume its support lies within the product of the reference supports.
Plant a tuple with its original weight in independent uniform slots,
one per list. Write $F$ for the density of the resulting measure
relative to the original lists. For $U\subseteq\mathcal J$ write
$P_U$ for its tuple marginal and $\rho_U=\bigotimes_{j\in U}\rho_j$.
\begin{lemma}[Overlaps of slots]\label{lem:overlap}
\begin{equation}\label{eq:moment}
 \E F^2\ \le\ \sum_{U\subseteq\mathcal J}
       L^{-|U|}\sum_z\frac{P_U(z)^2}{\rho_U(z)} .
\end{equation}
The empty term is the squared mass. A bound $P_U\le A_U\rho_U$
bounds the corresponding inner sum by $A_U$.
\end{lemma}
\begin{proof}
For fixed slots the density is the tuple mass divided by the product
of the reference probabilities at those slots. Average this expression
over the slot choices and square it using two independent choices.
If the choices agree exactly on $U$, averaging first over all
unshared entries gives the inner sum in~\eqref{eq:moment}. The
probability of this overlap is $L^{-|U|}(1-1/L)^{|\mathcal J|-|U|}$.
Dropping the last factor gives the bound.
\end{proof}

\subsection{A Matrix Estimate with Two Different State Spaces}
For a set $I\subseteq[k]$ consider measures of mass at most one
on transitions $u\to v$ for $i\in I$. Each transition has a phase
$\tau$ that may depend on $x_{[k]\setminus I}$ alone. The reference
probabilities on the two finite state spaces are $p(u),q(v)$.
Use only states of positive reference probability. We allow parallel
transitions. Suppose each endpoint measure for each $i$ has density
of second moment at most $K\ge1$ relative to its reference law.
Let $W$ be the larger state space size. Suppose there are functions
$f_u(x),g_v(x)$ of modulus one such that
\begin{equation}\label{eq:signal}
 \Rea\,\E_x\sum_{i\in I} x_i
       \sum_{u\to v}\mass_i(u\to v)\tau\,
                 \overline{f_u(x)}g_v(x)\ \ge\ \beta k .
\end{equation}
\begin{lemma}[Transition estimate]\label{lem:matrix}
Under these hypotheses $k\le C K^2\beta^{-4}\log(2W)$ for an
absolute constant $C$.
\end{lemma}
\begin{proof}
Delete transitions if either endpoint density exceeds $H=4K/\beta$.
A density $F$ loses mass at most $\E F^2/H$ at that endpoint.
The score drops by at most $\beta k/2$. The deletions are independent
of $x$. Define $B_i(u,v)$ as the retained phase-weighted mass
divided by $\sqrt{p(u)q(v)}$. Then $\|B_i\|_{\op}\le H$.
Indeed, for two unit vectors $a,b$ apply Cauchy--Schwarz using the
retained masses as weights to $|a_u|/\sqrt{p(u)}$ and
$|b_v|/\sqrt{q(v)}$. Each squared sum is at most $H$ by the endpoint
bounds. With the unit vectors $(\sqrt{p(u)}f_u)_u$ and
$(\sqrt{q(v)}g_v)_v$, the retained score is therefore at most
$\E\|\sum_{i\in I}x_i B_i\|_{\op}$.

Fix the signs outside $I$ and write $B=\sum_{i\in I}x_i B_i$.
For any integer $h\ge1$,
\[
 \E_{x_I}\|B\|_{\op}^{2h}
 \le \E_{x_I}\tr((BB^*)^h)
 \le W H^{2h}(2hk)^h.
\]
Each contributing word uses each index an even number of times.
Pairing equal occurrences and choosing an index per pair gives
at most $(2h-1)!!\,k^h$ words. Each absolute trace is bounded by
$WH^{2h}$. Taking $h=\ceil{\ln(2W)}$ gives
$\beta k/2\le O(H\sqrt{k\log(2W)})$, as required.
\end{proof}

\paragraph{How tuples become transitions.}
Split the roles into a left and a right side. A role on the left has
a length $L$ list at the left endpoint and a length $L-1$ list at
the right endpoint. Draw $L-1$ independent fillers and insert the
specified symbol at a uniform slot on the left. The right endpoint
keeps just the ordered fillers. Reverse the procedure for roles on
the right. The reference laws are the products of the corresponding
list laws. Equation~\eqref{eq:moment} applies to the planted roles
of each endpoint, as the remaining lists there are independent
fillers.

Use the same function of a symbol at either endpoint. For left
roles take the conjugate of the desired symbol function, and for
right roles take the desired function itself. Take the product of
these functions in each state. In $\overline{f_u}g_v$ the fillers
cancel and each desired factor appears once. This works for complex
functions of modulus one. It also works when a role represents
several symbols, by taking the product of their functions.
If the original alphabet sizes have product $M$, grouping disjoint
sets of roles gives $\log(2W)\le L(1+\log M)$.

\subsection{Paying for One Side at a Time}
For a role $j$ of size $m_j$ use the average of its reference law
and the uniform law as the list law. A marginalized tuple using a
single role $j$ costs a density factor of at most two. Each other
specified symbol costs at most $2m_j$ by the uniform part. Set
\[
 R_j=\max(1,m_j/L),\qquad R_U=\prod_{j\in U}R_j,\qquad R_\varnothing=1.
\]
Consider a side containing one block $B$ with reference law $\mu$
and a set $X$ of other roles. Use $\mu$ itself at $B$. If
$R_X\le L$, each nonempty term in~\eqref{eq:moment} is bounded
by $2^{|X|}$. Indeed, use the marginal at $B$ if included, or the
marginal of one selected role otherwise. The remaining factors give
at most $2^{|X|}R_X/L$. Thus a side meeting this product condition
has bounded second moment, independently of the alphabet of $B$.
The constants below may depend on the number of roles.

\section{The Product Estimate}\label{sec:product}
\begin{theorem}[Two blocks and $r$ other symbols]\label{thm:abstract}
Assume~\eqref{eq:score} for two blocks $B,C$ and $r$ more positions.
Each has a reference law. Let $M$ be the product of the alphabet
sizes. For every integer $L\ge1$,
\begin{equation}\label{eq:abstract}
       R_{[r]}\le L^2\quad\Longrightarrow\quad
       k\le C_r\gamma^{-8}L(1+\log M).
\end{equation}
Here $r$ can be zero. No joint marginal bounds are required after
the two blocks have been formed.
\end{theorem}
\begin{proof}
If we can partition $[r]$ into $X,Y$ with $R_X,R_Y\le L$, put
$B,X$ on the left and $C,Y$ on the right. The preceding calculation
and Lemma~\ref{lem:matrix} prove the result with $\beta=\gamma$.

Otherwise, in any order choose the first role $a$ at which the
running product exceeds $L$. Denote the preceding and following
roles by $X,Y$. Then
\begin{equation}\label{eq:split}
       R_X,R_Y\le L,\qquad m_a>L,\qquad m_a R_X R_Y\le L^3 .
\end{equation}
Write $p$ for the symbol at $a$ and $\alpha$ for its reference
law. Write $b,c$ for the block symbols and $\mu,\nu$ for their
reference laws. Use the notation $U\subseteq Y$ for a set of positions
and $y_U$ for a tuple of values. Let $T=\sum_iP_i$ be the measure
before any deletions. We use two tests on the $C,Y$ side and their
counterparts on the $B,X$ side.

\subsection*{Frequent Tuples Containing the Block}
For each $U\subseteq Y$, flag the values satisfying
\begin{equation}\label{eq:big}
   T(p,c,y_U)> D_U\nu(c),\qquad
                D_U=kR_{Y\setminus U}/L .
\end{equation}
Here $T(p,c,y_U)$ denotes a marginal. On the corresponding tuples
group $(p,c,y_U)$ into one symbol $s$. Its mass for any request
$i$ is at most $\nu(c)$, hence at most $(k/D_U)\rho(s)$ with
$\rho(s)=T(p,c,y_U)/k$. This subprobability law can be completed
to a probability law by adding arbitrary mass on the same alphabet.

Put $B,X$ on the left and $s,Y\setminus U$ on the right. For a
nonempty overlap on the right omitting $s$, the ordinary one-side
calculation applies since $R_Y\le L$. For an overlap containing
$s$, the term of~\eqref{eq:moment} is at most
\[
   2^{|Y|}\frac{k}{D_U L}\,R_{Y\setminus U}=2^{|Y|}.
\]
Thus any submeasure of these tuples with score at least $\beta k$
gives $k\le O_r(\beta^{-4}L(1+\log M))$.

\subsection*{Frequent Tuples Omitting the Block}
For every nonempty $U\subseteq Y$ flag the values satisfying
\begin{equation}\label{eq:small}
     T(p,y_U)> E_U\alpha(p),\qquad
                  E_U=k m_a R_{Y\setminus U}/L^2 .
\end{equation}
Group $(p,y_U)$ into a symbol $s$. For fixed $p$, at most $k/E_U$
values of $y_U$ qualify since $T(p)\le k\alpha(p)$. Thus the number
$h$ of possible flagged symbols is at most $k m_a/E_U$.
An empty class needs no argument. Use as list law for $s$ the
average of the uniform law on these $h$ symbols and a completion
of $T(p,y_U)/k$ restricted to them. The marginal for request $i$
is bounded by $\alpha(p)$ and hence by $2k/E_U$ times this law.
The minimum list probability is at least $1/(2h)$.

Use $B,X$ on the left and $C,s,Y\setminus U$ on the right.
Overlaps omitting $s$ are covered as before. For those including
$s$ but omitting $C$ we use the marginal bound for $s$. For those
including both we use the marginal at $C$ and the size bound on $s$.
Apart from a factor of at most $2^{|Y|+1}$ the two estimates are
\begin{equation}\label{eq:twoheavy}
 \frac{kR_{Y\setminus U}}{E_UL}=\frac{L}{m_a}\le1,
 \qquad
 \frac{hR_{Y\setminus U}}{L^2}\le1 .
\end{equation}
The transition estimate again applies. The factor $\alpha(p)$
in~\eqref{eq:small} is what permits both estimates.

\subsection*{Pairing the Remaining Tuples}
Apply the same tests on the other side, exchanging $(C,Y,\nu)$
and $(B,X,\mu)$. Assign every flagged tuple to its first successful
test in a fixed order. There are at most $2^{r+2}$ tests. If the
flagged classes together contribute at least $\gamma k/2$ in real
score, one has score at least $2^{-r-3}\gamma k$ and we are done.
Otherwise the unflagged measures $P_i^0$ have score at least
$\gamma k/2$. Their summed marginals obey the weak reverse
inequalities in~\eqref{eq:big} and~\eqref{eq:small} everywhere.

Write $Z_X(e)$ for the product of functions at the roles $B,X$,
and $Z_Y(e)$ for the analogous product at $C,Y$. Suppress the
argument $x$. For positive $\alpha(p)$ put
\[
 A_p=\sum_i\sum_{e:\,e_a=p}
       x_i P_i^0(e)\sigma_e Z_X(e)Z_Y(e).
\]
Cauchy--Schwarz with weights $k\alpha(p)$, followed by averaging
over $x$, gives
\[
 \E_x\sum_p\frac{|A_p|^2}{k\alpha(p)}
 \ \ge\ \frac1k\left|\E_x\sum_p z_p A_p\right|^2
 \ \ge\ \gamma^2 k/4 .
\]
In this expansion pairs $(e,e')$ of requests $(i,j)$ sharing $p$
have nonnegative weight
\begin{equation}\label{eq:pair}
                   \frac{P_i^0(e)P_j^0(e')}{k\alpha(p)} .
\end{equation}
Pairs with $i=j$ have total weight at most one since
$P_i^0(p)\le\alpha(p)$. We may assume $k\ge8/\gamma^2$, as smaller
$k$ satisfy~\eqref{eq:abstract} directly. Split the indices randomly
into $I,J$ by independent fair coins. A fixed split retaining $i\in I$,
$j\in J$ has real score at least $\gamma^2 k/32$ by averaging.
Its phase for the matrix indexed by $i$ is
$\sigma_e\overline{\sigma_{e'}}x_j$. This depends on no sign in $I$.

The left endpoint plants the roles $B,X$ of $e$ and $C,Y$ of $e'$.
The right endpoint plants $B,X$ of $e'$ and $C,Y$ of $e$. The
required product is
\[
 Z_X(e)\overline{Z_Y(e')}\ \cdot\
           \overline{Z_X(e')}Z_Y(e).
\]
Use the list construction of Section~\ref{sec:matrix}, with separate
roles for the two copies. Its larger state space satisfies
$\log(2W)\le 2L(1+\log M)$.

\subsection*{Checking Every Overlap at a Paired Endpoint}
Fix $i\in I$. Each endpoint has mass at most one. On the left
endpoint the first part alone is dominated by its original law for
$i$, since summing over partners in~\eqref{eq:pair} costs at most one.
The second part alone is dominated by the average of the original
laws over all $k$ requests, since $P_i^0(p)\le\alpha(p)$. Overlaps
confined to one part therefore satisfy the one-side bound.

For an overlap meeting both parts, write $F$ for the nonempty
selected roles of $B,X$ and $H$ for the nonempty selected roles
of $C,Y$. Denote their list laws by $\rho_F,\rho_H$. The first
tuple satisfies, uniformly in $p$ and the specified values $f$,
\begin{equation}\label{eq:first}
 \frac{P_i^0(p,f)}{\rho_F(f)L^{|F|}}\le
                  2^{|X|}R_X/L .
\end{equation}
Indeed one may drop the condition on $p$ and use the marginal of
$B$ if present, or that of one selected role otherwise.

Put $T_J^0=\sum_{j\in J}P_j^0$ and $U=H\cap Y$. For specified
values $h$ of $H$ the paired marginal is
\[
       P_i^{\rm left}(f,h)=
       \sum_{p:\,\alpha(p)>0}
               \frac{P_i^0(p,f)T_J^0(p,h)}{k\alpha(p)} .
\]
Here one must take care with the divisor $\alpha(p)$.

Apply Cauchy--Schwarz with weights $P_i^0(p,f)$ before summing
over $f$. The first factor is the marginal $P_i^0(f)$, which
satisfies~\eqref{eq:first} with $p$ dropped. The other factor
contains $P_i^0(p,f)$, whose sum over $f$ is at most $\alpha(p)$.
Thus the term in~\eqref{eq:moment} is at most
\begin{align}
 &\sum_{f,h}\frac{P_i^{\rm left}(f,h)^2}
      {\rho_F(f)\rho_H(h)L^{|F|+|H|}}\notag\\
 &\quad\le \frac{2^{|X|}R_X}{L}
       \sum_{p,h}\frac{T_J^0(p,h)^2}
               {k^2\alpha(p)\rho_H(h)L^{|H|}} .\label{eq:cross}
\end{align}
Zero denominators are omitted. For each fixed $p$, one factor of
$T_J^0(p,h)$ sums to at most $k\alpha(p)$. We bound the other
factor using the tests.

If $C\in H$, then
$T_J^0(p,h)/\rho_H(h)\le 2^{|U|}D_U\prod_{j\in U}m_j$
by~\eqref{eq:big}. There are at most $m_a$ choices of $p$.
If $C\notin H$ then $U$ is nonempty and the analogous bound is
$2^{|U|}E_U\alpha(p)\prod_{j\in U}m_j$ by~\eqref{eq:small}.
Now we sum $\alpha(p)$ over $p$. In the two cases the sum
on the right of~\eqref{eq:cross}, without its prefactor, is at most
\[
 2^{|U|}\frac{m_aD_UR_U}{kL}
     =2^{|U|}\frac{m_aR_Y}{L^2}
 \quad\text{or}\quad
 2^{|U|}\frac{E_UR_U}{k}
     =2^{|U|}\frac{m_aR_Y}{L^2},
\]
respectively. Thus~\eqref{eq:cross} is at most
$2^{|X|+|Y|}m_a R_X R_Y/L^3\le 2^{|X|+|Y|}$ by~\eqref{eq:split}.
For the right endpoint the original tuple supplies $C,Y$ and its
partner supplies $B,X$. The same calculation uses the tests on
$B,X$. There are only boundedly many overlaps. Lemma~\ref{lem:matrix}
with $\beta=\gamma^2/32$ proves~\eqref{eq:abstract}.
\end{proof}

\section{The Logarithmic Gain for Three Blocks}\label{sec:walk}
Suppose~\eqref{eq:score} has only three positions $a,B,C$ with
symbols $p,b,c$ and reference laws $\alpha,\mu,\nu$.
We will prove, for fixed $A,\gamma>0$,
\begin{equation}\label{eq:3}
 m_a,m_B,m_C\le k^A
       \quad\Longrightarrow\quad
 m_a=\Omega_{A,\gamma}(k^3/\log^2 k).
\end{equation}
The conclusion holds for any ordering of the three positions.

\subsection{A Weighted Walk}
Remove tuples whose individual real correlation with their phase in
\eqref{eq:score} is less than $\gamma/2$. The remaining score is
at least $\gamma k/2$. Set $\eta=\gamma/8$. We first show how to
discard mass at most $\eta k$ so that
\begin{equation}\label{eq:cap}
              \sum_i P_i^0(p,c)\le D_0\nu(c)
\end{equation}
for a constant $D_0=D_0(A,\gamma)$. This is a bound on weights,
even if the number of labels at a pair is large.

Make a weighted bipartite multigraph with left vertices $b$ and
right vertices $(p,c)$. The tuple for $i$ is an edge of color $i$,
weight $P_i(e)$ and phase $\sigma_e$. For each color, incident
weight is at most $\mu(b)$ on the left and $\nu(c)$ on the right.
Use current weighted degrees. Repeatedly remove a left vertex of
degree at most $\eta k\mu(b)$ and discard its edges, or a right
vertex of degree at most $D_0\nu(c)$ and save its edges. The
discarded mass is at most $\eta k$. The saved edges satisfy
\eqref{eq:cap}. We show there is no remaining nonempty graph
when neither operation applies, for large $k$.

Choose an integer $h>A$ and then $D_0$ so large that
$\binom{2h}{2}/D_0<(\gamma/2)^{2h}/2$. Give each side of the
remaining graph its degree-weighted probability law. For fixed $x$,
define the operator from right to left by
\[
       (T_x f)(u)=\frac{1}{d_u}\sum_{e=uv}
                 P_{i(e)}(e)\sigma_e x_{i(e)} f(v),
\]
where $d_u$ is the remaining weighted degree. Its adjoint averages
back with conjugate phases. Use the unit vectors
$f_L(b)=\overline{z_b(x)}$, $f_R(p,c)=z_p(x)z_c(x)$.
Every edge has real correlation at least $\gamma/2$. Convexity on
the eigenvalues of $T_xT_x^*$, Cauchy--Schwarz and Jensen give
\[
 \E_x\ip{f_L}{(T_xT_x^*)^h f_L}
    \ge \E_x\|T_x^* f_L\|^{2h}
    \ge \left|\E_x\ip{f_L}{T_x f_R}\right|^{2h}
    \ge (\gamma/2)^{2h}.
\]
Use the convention that the inner product conjugates its first entry.

Expand this expression using a walk of $2h$ steps starting on the
left in its degree law. At each step choose an incident edge in
proportion to its weight. Its probability of having any specified
color is at most $1/(\eta k)$ on departure from the left and
$1/D_0$ on departure from the right. For $k$ large the chance of
a repeated color is at most $\binom{2h}{2}/D_0$.

Fix a start $u$ and write $p_{v,S}$ for the probability of ending
at $v$ with all colors distinct and set of colors $S$. At all $h$
left departures the color must be in $S$, so
$p_{v,S}\le (2h/(\eta k))^h$. The contribution of such a path after
averaging over $x$ is, up to a phase, the Fourier coefficient at $S$
of $\overline{f_L(u)}f_L(v)$. Each of these functions has squared
Fourier mass one. By Cauchy--Schwarz the distinct-color contribution
in absolute value is at most
\[
 \left(\sum_{v,S}p_{v,S}^2\right)^{1/2}\sqrt{m_B}
 \le (2h/(\eta k))^{h/2} k^{A/2}=o(1).
\]
Together the two contributions contradict the lower bound.
Interchanging $B,C$ and repeating the removal on the saved edges
gives also $\sum_iP_i^0(p,b)\le D_0\mu(b)$. The real score is
still at least $\gamma k/4$.

\subsection{Two Lists per Endpoint}
Apply the pairing in~\eqref{eq:pair} to these retained measures with
$X=Y=\varnothing$. The split has score $\Omega_\gamma(k)$ for large
$k$. Each endpoint plants one symbol of $B$ and one of $C$.
The single-symbol marginals are dominated by $\mu,\nu$. For the
joint overlap,~\eqref{eq:cross} and~\eqref{eq:cap} give at most
$D_0m_a/(kL^2)$, using the other cap at the other endpoint. Thus
each endpoint density has second moment at most
\[
                   1+2/L+D_0m_a/(kL^2).
\]
Take $L=\ceil{\sqrt{m_a/k}}$. Lemma~\ref{lem:matrix} yields
$k=O_{A,\gamma}((1+\sqrt{m_a/k})\log k)$.
For sufficiently large $k$ the term proportional to $\log k$ alone
is less than $k/2$. Rearranging proves~\eqref{eq:3}.

\section{Proof of the Main Theorem and Further Bounds}\label{sec:conseq}
\subsection{One Product Estimate for Both Models}\label{sec:mainproof}
In each model we form two blocks of $t$ positions. The other
$r=n-2t$ positions remain separate. Theorem~\ref{thm:abstract}
bounds a product over these $r$ alphabets. The two block sizes enter
only through a logarithm.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Part \textup{(i)}.}
First we establish~\eqref{eq:prod} of Theorem~\ref{thm:prod}.
For an arbitrary $r$-set $S$, partition its complement into two
$t$-sets. Use their sum vectors as $B,C$ in
Section~\ref{sec:model}, with $k=N$. Each sum alphabet is at most
the product of the sizes of its member alphabets. Thus
$1+\log M\le D=1+\sum_j\log m_j$, and we can take
$\gamma=\sqrt3/2$. If the product in~\eqref{eq:prod} were at most
$L^2$, Theorem~\ref{thm:abstract} would imply
$N\le C_r\gamma^{-8}LD$. Taking $c_n$ sufficiently small rules
this out for every $L\le c_nN/D$. In fact the constant can be
taken as $2^{-O(r+1)}$. There are at most $2^{r+2}$ tests and
$2^{r+1}$ overlaps per endpoint, and each overlap costs at most
$2^{r+1}$. Lemma~\ref{lem:matrix} uses only fixed powers of these
quantities.

We can assume $\sum_j\log m_j\le4nw$. Otherwise
$\log m_*>4w$, and both length bounds follow since
$\alpha\le3$ and $F_{n,t}\le n\alpha$. For large $N$ put
$L=\floor{c_nN/(1+4nw)}$. Then $\log L=w-\log w-O_n(1)$.
For any $S$ of size $r$,~\eqref{eq:prod} gives
\[
    L^2<\prod_{j\in S}\max\{1,m_j/L\}
                   \le \max\{1,m_*/L\}^{r}.
\]
Consequently $m_*>L^{1+2/r}$. This proves the support bound and
\eqref{eq:equal}, because $s_j\ge\log m_j$.

To bound the total, put
$\mathcal A=\{j:m_j>L\}$ and $h=|\mathcal A|$. We must have $h>2t$,
since otherwise some $r$-set avoids $\mathcal A$. Write $d=h-2t$.
For any $d$-set $U\subseteq\mathcal A$ take
$S=U\cup([n]\setminus\mathcal A)$ in~\eqref{eq:prod}. This gives
$\sum_{j\in U}\log m_j>(d+2)\log L$.
Each index in $\mathcal A$ occurs in a fraction $d/h$ of these
subsets. Averaging yields
\begin{equation}\label{eq:active}
       \sum_j\log m_j\ge h(1+2/d)\log L\ge F_{n,t}\log L .
\end{equation}
Using $s_j\ge\log m_j$ once more gives~\eqref{eq:total}.

\emph{Part \textup{(ii)}.}
For the code, Section~\ref{sec:model} gives a positive constant
$\gamma$ depending only on $n,\lambda,\eps$. The ordinary adaptive
reduction for $t=1$ gives a constant depending on $n,\delta,\eps$.
In either case each individual alphabet has size at most $2nm$.
Forming the two blocks therefore gives $M\le(2nm)^n$.

We may take $m\le k^3$ since otherwise~\eqref{eq:ldc} holds already.
Put $L=\floor{ck/\log k}$ with $c>0$ sufficiently small in terms
of the fixed parameters. Then $C_r\gamma^{-8}L(1+\log M)<k$
for all sufficiently large $k$. As in part \textup{(i)},
Theorem~\ref{thm:abstract} forces
\[
              L^2<\max\{1,2nm/L\}^{r}.
\]
Hence $2nm>L^{1+2/r}$, giving~\eqref{eq:ldc}.
\end{proof}

\paragraph{The logarithmic improvement and the three groups.}
For $r=1$ the two blocks and one remaining role meet the hypotheses
of~\eqref{eq:3} when $m\le k^3$. The remaining alphabet has size at most
$2nm$, so~\eqref{eq:3} proves~\eqref{eq:ldcsharp}. The reductions
in Section~\ref{sec:model} give the same conclusions under the
adaptive hypotheses of Corollary~\ref{cor:adaptive}.
Section~\ref{sec:uniform} proves the DPF and exact XOR assertions
of Theorem~\ref{thm:one} with explicit constants.

For Theorem~\ref{thm:three}, assume $r\le t$. All three sets
$S,B,C$ are private. Under the stated budget each sum alphabet
has size at most $N^C$. Apply~\eqref{eq:3} with $k=N$ and the
sum over $S$ as the distinguished symbol to obtain~\eqref{eq:sharp}.

\paragraph{Reading the total coefficient.}
Since $(2t+d)(1+2/d)=2t+2+d+4t/d$, the real minimum on $d>0$
is at $2\sqrt t$. Clip this point to $[1,r]$ and try its floor
and ceiling to compute $F_{n,t}$ in Table~\ref{tab:examples}.

\paragraph{Other families of coalitions.}
The proof of~\eqref{eq:prod} also works when the privacy requirement
is specified by a downward-closed family containing all singletons.
Take any two allowed sets, remove their overlap from the second
set, and let $S$ be the complement of their union. Empty blocks
can use a constant symbol. For $S\ne\varnothing$ we obtain the
same product bound for this $S$, with a constant depending only on
$|S|$. This gives simultaneous constraints for different pairs of
coalitions without treating them as if their sizes were equal.

\subsection{What Short Keys Force on the Other Servers}\label{sec:unequal}
For any $r$-set $S$ define
\[
    \Lambda(S)=\max_{A\subseteq S}
              \left(\prod_{j\in A}m_j\right)^{1/(|A|+2)} .
\]
The empty set gives one. To compute the maximum, sort the $r$
sizes in decreasing order and try every prefix.

\begin{corollary}[Unequal keys]\label{cor:asym}
For the servers outside $S$, let $T$ be the sum of their expected
key lengths or the sum of their individual evaluation entropies.
Then
\begin{equation}\label{eq:asym}
        1+T+\sum_{j\in S}\log m_j
                      \ \ge\ c_{n,t}\frac{N}{\Lambda(S)} .
\end{equation}
If all $r$ keys in $S$ have length at most $s$, then
$1+T+rs\ge c_{n,t}N\,2^{-rs/(r+2)}$. In particular, if $s\le w$
then $T=\Omega_{n,t}(N^{2/(r+2)})$.
\end{corollary}

\begin{proof}
For $L\ge1$, the inequality $\prod_{j\in S}\max(1,m_j/L)\le L^2$
is equivalent to $\prod_{j\in A}m_j\le L^{|A|+2}$ for every
$A\subseteq S$. Thus $L=\ceil{\Lambda(S)}$ meets the hypothesis of
Theorem~\ref{thm:abstract}. To bound the two other alphabets, retain
tuples where the sum of the costs outside $S$ is at most $2T$.
For entropy use each realized cost $-\log\Pr[V_j=v]$ under the
marginal law at that server. Markov's inequality retains mass at
least $1/2$ at each address, including the trivial case $T=0$.
Each outside server has at most $2^{2T+1}$ selected symbols, by
counting binary strings of length at most $2T$ or atoms of mass
at least $2^{-2T}$. Use their original marginal bounds on each
private block, restricted and normalized on its selected support.
The character score is at least $\sqrt3 N/4$. Now apply
Theorem~\ref{thm:abstract} with
$\log M\le \sum_{j\in S}\log m_j+2t(2T+1)$ and
$L\le2\Lambda(S)$. The remaining claims follow from
$\Lambda(S)\le 2^{rs/(r+2)}$ and $\log N=o(N^{2/(r+2)})$.
\end{proof}

\begin{corollary}[Unequal probe alphabets]\label{cor:block}
In the nonadaptive model of~\eqref{eq:smooth}, suppose probe $j$
can use $b_j\ge1$ locations. Write $\Lambda_b(S)$ for the same
maximum with $b_j$ in place of $m_j$. Then for every $r$-set $S$,
\[
       1+\sum_{j=1}^n\log b_j
           \ \ge\ c_{n,t,\lambda,\eps}\frac{k}{\Lambda_b(S)} .
\]
If $b_j\le k$ on $S$, some other probe must have at least
$2^{\Omega_{n,t,\lambda,\eps}(k^{2/(r+2)})}$ possible locations.
\end{corollary}
\begin{proof}
The flags of Section~\ref{sec:model} change $b_j$ to at most
$2b_j$ and the maximum to at most $2\Lambda_b(S)$. Apply
Theorem~\ref{thm:abstract} with $L=\ceil{2\Lambda_b(S)}$.
If $b_j\le k$ on $S$, then $\Lambda_b(S)\le k^{r/(r+2)}$.
Subtract the at most $r\log k$ contributed by $S$ and average over
the remaining $2t$ probes.
\end{proof}

\subsection{Short Keys and Small Entropy}
We give the argument for both assertions about nonconstant costs
in Theorem~\ref{thm:prod}. For each $j$ let $Z_j$ denote either the
bit length of its possibly variable-length binary string or
$-\log\Pr[V_j=v]$ evaluated at $v=V_j$. The probability in the
second definition is the common marginal of that server. The
choices may differ by server. The sum $Z=\sum_j Z_j$ has the same
expectation at every address. Its distribution may depend on the
address, so take a uniform address in the next estimate.

Fix nonnegative integers $a_j$ and select the event
$\ceil{Z_j}=a_j$ for all $j$. Write $p$ for its average probability.
At server $j$ the selected vectors number at most $2^{a_j}$.
For lengths this counts strings of exactly that length. For
information this counts atoms of mass at least $2^{-a_j}$. Retain
the selected measures with their original weights. The score
parameter is at least $\sqrt3 p/2$, and each private block still
has its original dominating law. Suppose $\sum_j a_j\le 5nw$ and
$p\ge w^{-n-2}$. Theorem~\ref{thm:abstract} gives the product bound
for these selected alphabets with
\[
              L=\floor{c'_nNw^{-8(n+2)}/(1+5nw)}
\]
for sufficiently small $c'_n>0$ and large $N$. In particular
\eqref{eq:active} implies
$\sum_j a_j\ge F_{n,t}w-O_{n,t}(\log w)$.
The implied constant is uniform over the profiles under consideration.

There are $O_n(w^n)$ profiles with $\sum_j a_j\le5nw$.
Since $\sum_j a_j<Z+n$, we conclude that for some $C_{n,t}$
\[
  \Pr[Z<F_{n,t}w-C_{n,t}\log w]=O_n(w^{-2}).
\]
Taking expectations gives the claimed bounds. Marginal privacy
transfers the expectation to every address. This last step makes
no assertion about the tail at an individual address.

\subsection{How the Binary Models Are Related}\label{sec:binary}
We spell out the standard tabulation and unit-message arguments
of~\cite{BPP,BGIK,GKST,KT} to track joint laws and support sizes.
For an XOR DPF on $N$ addresses, label the $j$th block of a linear
code by its evaluation vectors. The entry for $v$ on a message
$y\in\F_2^N$ is $\langle v,y\rangle$. Sampling the DPF at $i$
with payload one gives an exact XOR decoder with joint privacy of
every $t$ probes. Nonuniformity can be handled while preserving
this privacy. For $m_*=\max_j m_j$, give $v$ in block $j$ exactly
$\ceil{m_*\Pr[V_j=v]}$ copies. Each block then has at most $2m_*$
positions. Choose a fresh independent uniform copy per probe.
The copying rule uses only the selected vector in that block, so
every joint privacy condition persists. Each code position is read
with probability at most $1/m_*$. Corrupting a fraction $1/(8n)$
of the resulting word costs at most $1/4$ in success probability.

Conversely, take a linear code on $N+1$ message bits with an exact
nonadaptive XOR decoder whose every $t$ probe locations jointly
hide the requested bit. The sum of the sampled columns is the
requested unit vector with probability one, since equality holds
on each basis message. Use the last bit for payload zero and delete
the last coordinate of every column. Sending the sampled locations
as keys gives a DPF on $N$ addresses with perfect $t$-privacy.
This converse uses exact XOR recovery and joint privacy. We make
no such inference from ordinary error tolerance alone.

\subsection{Comparison with Ordinary Code Bounds}\label{sec:comparison}
We compare polynomial exponents at fixed $n,t$ for $n\ge2t+1$.
For ordinary binary $q$-query codes, the established exponent is
$q/(q-2)$ up to powers of logarithms. See Kerenidis and de
Wolf~\cite{KdW} and the discussion of the even case in~\cite{JM},
and Basu et al.~\cite{BHKL} and Janzer and
Manohar~\cite[Theorem~1]{JM} for odd $q$.
For the comparison take exact XOR recovery with joint privacy,
as in Zyskind~\cite[Corollary~6.2]{Z}. We also give the argument
for binary DPFs with unequal marginal probabilities.

\paragraph{Fixing some probes gives a stronger benchmark.}
Choose any $t-1$ servers. Fix their evaluation vectors to a tuple
of positive probability. Its probability is the same for every
address. For each remaining server the conditional law of its vector
is independent of the address, since the fixed set together with
that server has size $t$. The fixed XOR is a constant vector.
Add this vector to the output of one remaining server. This gives a
one-private DPF with $q=n-t+1$ servers and no increase in any of
the remaining support sizes.

Let $m_*$ bound the original individual support sizes. If a remaining
vector has probability $p$, put $\ceil{m_*p}$ copies of its column in
the corresponding block of a binary linear code on $N$ message bits.
Its encoded bit is the inner product with that column over $\F_2$.
The total length is at most $2qm_*$. Choose a uniform copy on each
probe. Every position is read with probability at most $1/m_*$,
and the XOR gives the requested bit exactly. At relative distance
$1/(8q)$, a union bound gives success at least $3/4$. Thus the
ordinary lower bounds apply with $q=n-t+1$. Starting with an exact
XOR decoder of length $m$, use its outputs on the unit messages
to obtain the vectors first, with $m_*\le m$.

\begin{table}[ht]
\centering
\caption{Powers of the message length in lower bounds for exact
XOR decoding with private groups of probes. For binary DPFs the
same numbers multiply the leading $\log N$ term for the longest
key. The middle two columns follow from ordinary code bounds. Logarithmic factors are suppressed.}\label{tab:old}
\begin{tabular}{@{}cccc@{}}
\toprule
$(n,t)$ & Ignore joint privacy & Fix $t-1$ probes & Theorem~\ref{thm:main}\\
\midrule
$(4,1)$ & $2$ & $2$ & $2$\\
$(5,2)$ & $5/3$ & $2$ & $3$\\
$(6,2)$ & $3/2$ & $5/3$ & $2$\\
$(7,2)$ & $7/5$ & $3/2$ & $5/3$\\
$(8,3)$ & $4/3$ & $3/2$ & $2$\\
\bottomrule
\end{tabular}
\end{table}

For $t>1$, even after fixing these probes the difference in exponents is
\[
   \left(1+\frac{2}{n-2t}\right)
     -\left(1+\frac{2}{n-t-1}\right)
      =\frac{2(t-1)}{(n-2t)(n-t-1)}>0 .
\]
It persists when $n>2t+1$. For $t=1$ and $n\ge4$ there is no such
gain. Grouping the two $t$-sets into single locations and simply
applying the ordinary $(n-2t+2)$-query bound would charge alphabets
as large as $m_*^t$. The proof in Section~\ref{sec:product} avoids
this power by using the two grouped alphabets only in the logarithm
of the matrix dimension.

The comparison is with these deductions, without any assertion of
optimality among all possible uses of earlier work. In particular,
a larger exponent for decoders satisfying~\eqref{eq:smooth} with
$t>1$ does not improve the exponent for unrestricted $n$-query
codes. For decoders with errors one cannot in general fix probe
locations and assume that the original worst-case success probability
survives the conditioning.

\section{Explicit Bounds for Exactly \texorpdfstring{$2t+1$}{2t+1} Servers}\label{sec:uniform}
Here $t$ can grow with the number of addresses. We give a direct
argument for DPFs that uses exact reconstruction. It avoids the
dependence on the correlation parameter in the walk of
Section~\ref{sec:walk}.

\begin{theorem}[A uniform bound]\label{thm:uniform}
Let $n=2t+1$ and $N\ge2$ with $w=\log N$. Put
\begin{equation}\label{eq:bt}
    z=\max\{1,\log(N/t)\},\qquad
    b=\max\{0,3z-2\log z-20\}.
\end{equation}
For any finite abelian group and any fixed nonzero payload, let
$S=\sum_j\log m_j$. Then
\[
     S\ge(2t+1)b,\qquad
     \max_j s_j\ge b,\qquad
     \sum_j s_j\ge (2t+1)b .
\]
In fact, if $S\le3tb$, every $m_j$ is at least $2^b$.
\end{theorem}

In particular, for all $t$ the simpler statement
\begin{equation}\label{eq:displayt}
 \frac{\sum_j s_j}{2t+1}
       \ge 3w-2\log w-3\log t-20
\end{equation}
holds. For $N\ge 2t$, use $z=w-\log t\le w$.
For $N<2t$ the right side is negative.
The bound in~\eqref{eq:bt} retains the smaller logarithmic correction.
The loss $3\log t+20$ in~\eqref{eq:displayt} is per server on average.
It gives no unconditional lower bound of this size on the shortest
key. We have not optimized the numerical constant.

\subsection{Limiting Ambiguity About an Address}
Split the addresses into $I,R$ with $|R|=H=\ceil{N/2}$
and $|I|=\floor{N/2}$.
For $j\in R$ write $u_j$ for the full point vector.
\begin{lemma}\label{lem:explicitlists}
Suppose $\mathcal X\subseteq G^N$, $0<\eta<1$ and $a$ is a
positive integer with
\[
      4a\le\eta H,\qquad
      |\mathcal X|<(\eta H/(4a))^a .
\]
There are lists $D(y)\subseteq R$ of size at most $2a-1$ such that
for each $x\in\mathcal X$, at most $\eta H$ indices $j\in R$
fail the test $j\in D(u_j-x)$.
\end{lemma}
\begin{proof}
Join each left vertex $x\in\mathcal X$ to $u_j-x$ on the right
by an edge labeled $j$ for every $j\in R$. At either endpoint all
incident labels are distinct. Repeatedly remove any left vertex of
degree at most $\eta H$ or right vertex of degree at most $2a-1$.
On a right removal record the remaining labels in its list.

If a nonempty graph survives, start at a left vertex and walk $2a$
steps without reusing a label. Each left departure offers at least
$\eta H/2$ choices. At the $h$th right departure at least
$2a-2h+1$ choices remain. The endpoint differs from the start in
exactly the $2a$ labeled coordinates, since the increments alternate
between $-u_j$ and $+u_j$ and $g\ne0$. Thus a given endpoint admits
at most $(2a)!$ walks, one per order. The number of endpoints is at
least
\[
   \frac{(\eta H/2)^a}{(2a)!}
              \prod_{h=1}^a(2a-2h+1)
       =\frac{(\eta H/4)^a}{a!}
       \ge (\eta H/(4a))^a ,
\]
a contradiction. At most $\eta H$ labels were discarded at each
left vertex. Empty lists suffice for unused right vertices.
\end{proof}

\subsection{A Finite Estimate for the Distinguished Server}
Fix any one server and call its evaluation vector $A$.
Put the other servers into two groups of $t$, with sum vectors
$B,C$. These three marginal laws $\alpha,\mu,\nu$ are independent
of the target. Write $M=|\supp A|$. At any fixed target, two
of the three vectors determine the third. Consequently
\begin{equation}\label{eq:privatehalf}
  \log|\supp B|,\ \log|\supp C|\ \le S/2,\qquad
  \log|\supp B|+\log|\supp C|\le S .
\end{equation}
For example, $B$ is a function of the vectors inside its group
and also, at this target, of all remaining vectors. Take the
smaller of the two resulting bounds.

Assume the list lemma applies to both $\supp B,\supp C$ with
the same $\eta,a$, and let $d=2a-1$. Alternatively we can take
the full list $R$ everywhere, in which case $d=H$ and $\eta=0$.
For any positive integer $L$ such that $LS\le |I|/2$, we claim
\begin{equation}\label{eq:finiteM}
  M\ \ge\ \frac{H L^2}{d}
        \left(\frac{(1-2\eta)^2}{4}-\frac2L\right)
         \qquad(0\le\eta<1/2).
\end{equation}

\paragraph{Pairing two executions.}
For $i\in I$, sample $J$ uniformly in $R$ and $A$ independently
with law $\alpha$. Given $A,J$, independently sample
$(B_i,C_i)$ for target $i$ conditional on $A$, and $(B',C')$
for target $J$ conditional on $A$. In the second execution keep
only outcomes satisfying
\[
              J\in D_B(A+C'),\qquad J\in D_C(A+B').
\]
Since $A+C'=u_J-B'$ and $B'$ is independent of $J$, the first
test loses probability at most $\eta$. The second loses at most
$\eta$ as well. Let $q\ge1-2\eta$ be the retained mass.

Let $P_i,Q_i$ denote the retained measures of $(B_i,C')$ and
$(B',C_i)$ respectively. Both have marginals dominated by $\mu,\nu$.
For either $P=P_i,Q_i$,
\begin{equation}\label{eq:chi}
      \sum_{b',c'}\frac{P(b',c')^2}{\mu(b')\nu(c')}
                               \le d M/H .
\end{equation}
Indeed, write $F(a',c')$ for the retained mass of $(A,C')$.
The first list test and the independence of $C'$ from $J$ give
$F(a',c')\le d\nu(c')/H$. Moreover
$\sum_{c'}F(a',c')\le\alpha(a')$. Thus the left side with
$F,\alpha,\nu$ in place of $P,\mu,\nu$ is at most $dM/H$.
Writing $W(b'\mid a')$ for the conditional law of $B_i$ given
$A=a'$, Cauchy--Schwarz gives
\[
 P_i(b',c')^2\le \mu(b')\sum_{a'}W(b'\mid a')
                                  F(a',c')^2/\alpha(a').
\]
Divide by $\mu(b')\nu(c')$ and sum to prove~\eqref{eq:chi}.
All denominators are restricted to positive support. For $Q_i$
interchange $B,C$ and use the second test.

\paragraph{Measuring a shift by one coordinate.}
Independently draw two lists of length $L$ from $\mu,\nu$.
Let $Z$ be the sum of the first list minus the sum of the second,
projected onto $I$, with law $\rho$. By~\eqref{eq:privatehalf},
its Shannon entropy in bits satisfies $\mathrm H(Z)\le LS\le |I|/2$.
For $v_i=u_i|_I$,
\begin{equation}\label{eq:entTV}
  \sum_{i\in I}\bigl(1-\TV(\rho,\rho+v_i)\bigr)\le \mathrm H(Z).
\end{equation}
Here $\rho+v_i$ is the translated law and $\TV$ is half the
$\ell_1$ distance. To prove the inequality, fix the other coordinates
and let $p$ be the conditional law at $i$, with largest mass $h$.
If $h\le1/2$ then $\mathrm H(p)\ge1$. If $h>1/2$, binary entropy
gives $\mathrm H(p)\ge2(1-h)$, and $\TV(p,p+g)\ge2h-1$ at a largest
atom. Average over the other coordinates and sum over $i$, using
the entropy chain rule and the fact that conditioning reduces entropy.

Plant $P_i$ or $Q_i$ in one uniform slot of each list, retaining its
original mass. The density has mean $q$ and variance at most
$2/L+dM/(HL^2)$ by Lemma~\ref{lem:overlap} and~\eqref{eq:chi}.
The empty overlap contributes at most $q^2$, which cancels when
bounding the variance. By Cauchy--Schwarz and projection, the
resulting law of the difference is within half the square root of
this bound of $q\rho$ in total variation. Use the same fillers and
slots for both choices. Since
\[
      (B_i-C')-(B'-C_i)=u_i-u_J ,
\]
the two projected differences differ by $v_i$. The triangle
inequality gives
\[
 q\TV(\rho,\rho+v_i)\le\sqrt{2/L+dM/(HL^2)} .
\]
At least one distance is at least $1/2$ by~\eqref{eq:entTV}.
Rearranging proves~\eqref{eq:finiteM}.

\subsection{Proof of Theorem~\ref{thm:uniform}}
If $b=0$ the result is immediate. Suppose $b>0$ and $S\le3tb$.
We prove $M\ge 2^b$ for every choice of distinguished server.
The function $3z-2\log z-20$ is increasing for $z\ge1$ and is
negative at $8$, so $z>8$ and $N/t=2^z$.

\paragraph{The range $8<z\le10$.}
Use the full lists and $L=16$. In this range $192b\le2^z-1$.
Indeed, up to $z=9$ use $b\le1$. For $z=9+v$ with $0\le v\le1$
use $b\le1+3v$ and $2^z\ge512(1+2v/3)$.
Thus $LS\le48tb\le(N-1)/4\le |I|/2$. Equation~\eqref{eq:finiteM} gives
$M\ge16^2(1/4-2/16)=32>2^b$, since $b<4$.

\paragraph{The range $z\ge10$.}
Set $\eta=1/8$ and $a=8t$. The list lemma applies. Indeed
$4a\le \eta H$, and by~\eqref{eq:privatehalf} the larger block
has logarithmic size at most
\[
       3tb/2 < 8t(z-9)
            \le a\log(\eta H/(4a)).
\]
For the strict inequality, at $z=10$ we have $b<7/2$ and thereafter
$b$ increases at rate at most three.

Choose $L=\floor{(N-1)/(12tb)}$, so $LS\le(N-1)/4\le |I|/2$.
We record the rounding details. For $v=z-10\ge0$,
\[
  2^z-1\ge1024(1+2v/3+2v^2/9)-1>276(7/2+3v)\ge276b.
\]
The first inequality uses $\ln 2>2/3$. The difference in the
strict inequality is a quadratic with positive leading coefficient
and negative discriminant. Hence $L\ge23$. Since $\floor y\ge
(23/24)y$ for $y\ge23$ and $b\le3z$, we have
$L\ge (23/24)(1-1/N)2^z/(36z)\ge2^z/(40z)$ since $N\ge1024$.
Use $d=16t-1$ and $9/64-2/23>1/20$ in~\eqref{eq:finiteM} to get
\[
    M\ \ge\ \frac{N}{32t}\frac{2^{2z}}{1600z^2}\frac1{20}
       = \frac{2^{3z}}{1\,024\,000\,z^2}
       >\frac{2^{3z}}{2^{20}z^2}=2^b .
\]
This proves the individual assertion. Summing it gives
$S\ge(2t+1)b$. If $S>3tb$, this last bound already holds because
$3t\ge2t+1$. Finally $s_j\ge\log m_j$ for fixed lengths.
This proves~\eqref{eq:newmain} in Theorem~\ref{thm:one}.
\hfill$\square$

\subsection{What the Explicit Bound Gives for Codes}
\begin{corollary}[Exact XOR recovery]\label{cor:exactt}
Let a binary code of length $m$ encode $k$ bits. Suppose it has an
exact nonadaptive XOR decoder using $2t+1$ locations, and every $t$
locations jointly hide the requested index. For $k\ge2t$,
\[
     m\ge \frac{(k/t)^3}{2^{20}(\log(k/t))^2}.
\]
No linearity of the encoder is required.
\end{corollary}
\begin{proof}
Label each position by its vector of output bits on the $k$ unit
messages. For a request $i$ the XOR of the sampled vectors is $e_i$
almost surely, because all $k$ unit messages are recovered exactly
on a common probability-one event. Thus these vectors meet
\eqref{eq:dpf} for a fixed binary payload with $k$ addresses and
at most $m$ possible symbols per probe. Apply Theorem~\ref{thm:uniform} with $N=k$.
\end{proof}

\paragraph{Allowing an arbitrary answer rule.}
For comparison, we spell out a more conservative bound in the
nonadaptive model of~\eqref{eq:smooth}, where the decoder may err.
For $n=2t+1$ let
\[
  \gamma=\frac{2\eps}{\lambda 2^{2t+1}},\qquad h=8t,\qquad
  D=64h^2(2/\gamma)^{2h},\qquad P=2^{50}t\gamma^{-8}D .
\]
Then for every $k\ge2$ the proof gives
\begin{equation}\label{eq:noisy}
              m\ge \frac{k^3}{4P^2(\log k)^2}.
\end{equation}
Thus the polynomial dependence on $t$ in Corollary~\ref{cor:exactt}
is specific to exact XOR recovery in this argument.

To check~\eqref{eq:noisy}, injectivity gives $m\ge k$. We may take
$m\le k^3$ and $k>P$, since otherwise the result follows at once.
In Section~\ref{sec:walk} both large alphabets are at most
$(2m)^t\le k^{4t}$. With $\eta=\gamma/8$ and $D_0=D$,
we have $\eta k\ge D$ and $\sqrt k\ge512h/\gamma^5$ by the choice
of $P$. The repeated-color contribution is at most
$\binom{2h}{2}/D<(\gamma/2)^{2h}/4$. The distinct-color estimate
is at most
\[
       \left(\frac{2h}{\eta\sqrt{k}}\right)^{h/2}
                 \le 2^{-h/2}(\gamma/2)^{2h}.
\]
This justifies both prunings. Use $L=\ceil{\sqrt{D m_a/k}}$
with $m_a\le 2m$ in the two-list argument. Then $K\le4$,
$\beta\ge\gamma^2/128$ and
$\log(2W)\le 17tL\log k$.
In Lemma~\ref{lem:matrix} the absolute constant may be taken as
$2^{10}$, by $\ceil{\ln(2W)}\le 2\log(2W)$ in its trace estimate.
Consequently
\[
 k\le 2^{47}t\gamma^{-8}L\log k
 \le P(1+\sqrt{m/k})\log k
 \le 2P\sqrt{m/k}\log k .
\]
Squaring proves~\eqref{eq:noisy}.

\section{When Two Private Coalitions Cover the Servers}\label{sec:twoblocks}
Let $t<n\le2t$ and $d=n-t$. Two private groups now cover all
$n$ positions. We start from the two-group obstruction in
Zyskind~\cite[Theorem~6.1]{Z}. Conditioning on their overlap
will give a conditional entropy bound for general payloads.

\subsection{Distributed Point Functions}
Put
\[
   H_0=
   \begin{cases}
       (N-1)\log\operatorname{ord}(g)&
                     \text{for one fixed nonzero payload }g,\\
       N\log|G|&\text{when all payloads are allowed and hidden}.
   \end{cases}
\]
\begin{theorem}[Linear cost]\label{thm:cover}
For disjoint $A,D\subseteq[n]$ of sizes $d$ and $2t-n$,
respectively, $H(K_A\mid K_D)\ge H_0$. In particular, the minimum
total fixed length is
\[
                  \frac{n}{n-t}H_0+O_{n,G}(1).
\]
\end{theorem}
\begin{proof}
Write $B=[n]\setminus(A\cup D)$, also of size $d$. Given any
positive-probability value of $K_D$, the vector $Z=\sum_{j\in D}V_j$
is fixed. The laws of $X=\sum_{j\in A}V_j$ and
$Y=\sum_{j\in B}V_j$ conditioned on this value do not depend on
the target, because $|A\cup D|=|B\cup D|=t$. For every admissible
target vector $u$, the law of $X$ is that of $u-Z-Y$.
It is therefore invariant under translation by the subgroup
generated by all differences of admissible targets. Within each
coset of that subgroup the law is uniform.

For fixed $g$ the subgroup consists of the vectors over
$\langle g\rangle$ with sum zero. Its first $N-1$ coordinates are
free and the differences $u_i-u_N$ generate it. With hidden arbitrary
payloads, the zero vector and all single-coordinate vectors are
admissible, so the subgroup is $G^N$. Thus $X$ has conditional
entropy at least $H_0$, and its keys have at least as much.
Averaging $\sum_{j\in A}s_j\ge H_0$ over the $d$-sets proves
the lower bound.

\paragraph{A matching construction.}
We describe the packing explicitly. It uses the polynomial sharing
idea of Shamir~\cite{Shamir} and the multi-secret method of Franklin
and Yung~\cite{FY}. For arbitrary payloads share the $N$ coordinates
of the target in $G$. For fixed payload, subtract $u_N$ and share
only the first $N-1$ coordinates in $\langle g\rangle$. The last
coordinate of this difference is the negative of the sum of the
others. Restoring it is an additive map. One designated server
then adds $u_N$ locally.

Decompose the group being shared into cyclic prime-power factors.
For one factor $R_0=\Z/p^a\Z$ let $s$ be the least positive integer
with $p^s\ge n$. Use a monic degree-$s$ polynomial $f$ over $R_0$
whose reduction modulo $p$ is irreducible, and set
$R=R_0[T]/(f)$. One element of $R$ stores $s$ coordinates. Choose
$n$ evaluation points with distinct residues in $R/pR=\F_{p^s}$.
Their pairwise differences are units. Indeed an inverse modulo $p$
lifts by the finite geometric series for $(1-pz)^{-1}$ since
$p^a=0$. Consequently every square Vandermonde matrix on distinct
chosen points with powers starting at zero is invertible.

In each batch put $d$ packed elements into the coefficients of
degrees $t,\ldots,n-1$ of a polynomial over $R$. Fill degrees
$0,\ldots,t-1$ with fresh independent uniform elements. Give each
server its evaluation. Any $t$ evaluations are uniform by the
smaller Vandermonde matrix. With all $n$ evaluations the larger
matrix recovers all coefficients. Its inverse writes the $d$ desired
coefficients as the sum of one linear function of each evaluation.
Each server computes its own contribution, unpacks the coordinates
and discards any padding.

For $b$ coordinates in this factor, each server receives
$\ceil{b/(ds)}$ ring elements. Encode the whole tuple by a single
fixed-length index, costing at most
\[
 \ceil{\ceil{b/(ds)}\,s\log(p^a)}
       \le b\log(p^a)/d+s\log(p^a)+1
\]
bits. Sum over the fixed set of factors and the $n$ servers.
This proves the claimed additive error in both cases.
\end{proof}

For instance, in the binary case one may take $s=\ceil{\log n}$
and send $s\ceil{N/(ds)}$ bits per server for hidden payloads.
If $t\ge n$, the whole key tuple would be independent of the target
although it determines that target. This is impossible as soon as
there are two distinct admissible targets.

\subsection{Locally Decodable Codes}
\begin{proposition}[Two private groups]\label{prop:two}
For $t<n\le2t$, a binary code satisfying the nonadaptive hypotheses
of~\eqref{eq:smooth} has $m\ge2^{\Omega_{n,t,\lambda,\eps}(k)}$.
The conclusion holds for the adaptive conditions of
Corollary~\ref{cor:adaptive} with constants also depending on
$\delta$, and for ordinary two-query LDCs with fixed $\delta,\eps>0$.
\end{proposition}
\begin{proof}
Form two nonempty blocks of sizes at most $t$ in
Section~\ref{sec:model}. Take $L=1$ and $r=0$ in
Theorem~\ref{thm:abstract}. Its product hypothesis holds because
the empty product is one. The product of the two alphabet sizes
is at most $(2nm)^n$ in each of the reductions, so $k=O(\log(2m))$.
\end{proof}

\section{What Remains Open}
\paragraph{Can three keys all have logarithmic length?}
With three servers and privacy for one server, Theorem~\ref{thm:one}
gives a total of at least $9w-6\log w-O(1)$ bits for $w=\log N$.
Three keys of $4w$ bits each are still consistent with our bounds.
Proving a general $\omega(w)$ lower bound would require ruling out
all polynomial support sizes simultaneously. For binary DPFs,
Section~\ref{sec:binary} relates this question to the existence of
polynomial-length codes with exact, private three-probe XOR recovery.
It does not reduce the full problem for arbitrary output groups to
binary codes.

\paragraph{Can more than two private groups help?}
The proof selects two disjoint groups $B,C$ of size $t$ and uses the
remaining positions separately. When $r>1$, the estimate
in~\eqref{eq:twoheavy} treats a frequent tuple as one symbol and
uses either its marginal law or the number of its possible values.
Other private groups can meet several parts of the tuple. Can their
joint distributions improve the product bound, or save a logarithmic
factor as in the case $r=1$?

\medskip
\noindent\small\textbf{AI disclosure.} The mathematical arguments, computational
methods, and manuscript were primarily produced by GPT-6.3 Astra. The author
selected the research topic, provided the prompts, and requested further
investigations.
\end{document}